\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
            urlcolor=blue!40!black]{hyperref}
\newcommand{\manuscripttitle}{Finite-energy momentum tails obstructing classical Vlasov--Maxwell continuation}
\newcommand{\manuscriptkeywords}{relativistic Vlasov--Maxwell system, momentum tails, classical continuation, charge concentration}
\hypersetup{pdftitle={Finite-energy momentum tails obstructing classical Vlasov-Maxwell continuation},
  pdfauthor={Joseph M. Shunia},
  pdfsubject={A smooth finite-energy datum with local classical solvability and no global classical continuation},
  pdfkeywords={\manuscriptkeywords}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title{\vspace{-1.5\baselineskip}\manuscripttitle}
\author{Joseph M. Shunia\thanks{Independent researcher, Ann Arbor, Michigan, United States.
  Email: \href{mailto:jshunia@gmail.com}{\texttt{jshunia@gmail.com}}.}}
\date{December 6, 2026}
\begin{document}
\maketitle
\vspace{-\baselineskip}
\begin{abstract}
For the three-dimensional, one-species relativistic Vlasov--Maxwell system,
we construct smooth finite-energy initial data with a local classical
solution and no classical continuation through time one. The particle
density has seven bounded derivatives, belongs to unweighted $H^5$ and
has compact spatial support. Infinitely many momentum packets focus at one
point under any proposed continuation. For each bounded decreasing radial momentum envelope $a$ with
$\int_1^\infty r^2a(r)\,dr=\infty$, we construct such data bounded by $a$. If the integral converges, finite electric impulse on a
backward light cone bounds the density at its tip. We also deduce from
the compact-data global theorem that smooth compatible finite-energy data
generate a unique global classical solution whenever their initial
momentum support is bounded on each bounded spatial ball.
\\[2mm]
\\[2mm]
\end{abstract}

\section{Introduction}

A particle of momentum magnitude $P$ has relativistic speed close to one.
A bounded force changes its velocity by only $O(P^{-1})$ over a fixed
time interval. This permits very energetic particles to retain a prescribed
focusing pattern even when their common electromagnetic field is unknown.
Consider momentum shells of scale $P_k=2^{10k}$, with particle amplitude
$P_k^{-3}$ and spatial width $\delta_k=2^{-4k}$ around trajectories aimed
at one point. The kinetic-energy cost of the $k$th shell is of order
$P_k\delta_k^3=4^{-k}$, whereas its charge-density contribution at a
perfect focus is of order one. The summability of the first quantity
and divergence of the sum of the second suggest a counterexample to
continuation. Making this heuristic a classical initial-value problem
requires smooth initial fields and a local solution for the full infinite
tail. Those are the two additional parts of the construction below.

Ben-Artzi, Calogero and Pankavich~\cite{BCP} constructed spherically
symmetric smooth global solutions with arbitrarily large finite charge
density and electric field. Their Theorems~1--2 allow initially small
density and field, or prescribed mass and focusing time. We use a similar comparison
with free streaming to follow infinitely many packets aimed at one point.

OpenAI~\cite{OAI} proves global classical existence and uniqueness for the
three-dimensional one-species system with smooth nonnegative particle data
compactly supported in position and momentum. The initial fields satisfy
both Gauss constraints, have finite energy and have bounded derivatives
of all orders. We replayed the published Lean proof on its pinned toolchain.
The data constructed here have unbounded momentum support.

ProofAtlas~\cite{Atlas} asks whether \emph{every} sufficiently regular
finite-energy datum yields a global classical solution. Its scope note
allows momentum tails. For the broad class that includes smooth compatible
data admitting a local classical solution, Theorem~\ref{thm:main} gives a
negative answer. Sections~\ref{sec:packets} and~\ref{sec:lifespan}
construct one such datum and prove short-time existence. Any global
classical solution for this datum would have finite charge density at the
origin at time one. Section~\ref{sec:focus} proves that the focusing
packets make this density diverge.

The \href{https://github.com/jshunia/autoresearch/tree/main/rvm-focusing-tails/lean}{accompanying Lean formalization}~\cite{LeanTails}
verifies the transport step
in this contradiction. For a proposed classical solution satisfying the initial packet lower bounds, Lean proves $f(1,0,\cdot)\notin L^1(\mathbb R^3)$. It also verifies
the finite-electric-impulse upper bound in Section~\ref{sec:envelopes}.
The smooth data construction, its energy estimates and short-time
existence are proved on paper. Section~\ref{sec:localization} gives a
separate written proof of global evolution when initial momenta are
bounded on each spatial ball.

We work in Gaussian units, writing
\begin{equation}\label{eq:moments}
 v(p)=\frac{p}{\sqrt{1+|p|^2}},\qquad
 \rho(t,x)=\int_{\mathbb R^3}f(t,x,p)\,dp,\qquad
 j(t,x)=\int_{\mathbb R^3}v(p)f(t,x,p)\,dp.
\end{equation}
The relativistic Vlasov--Maxwell system is
\begin{align}
 \partial_t f+v\cdot\nabla_x f+(E+v\times B)\cdot\nabla_p f&=0,
       \label{eq:vlasov}\\
 \partial_t E=\nabla\times B-4\pi j,\qquad
 \partial_t B&=-\nabla\times E,\label{eq:maxwell}\\
 \nabla\cdot E=4\pi\rho,\qquad \nabla\cdot B&=0.\label{eq:constraints}
\end{align}
Its total energy is
\begin{equation}\label{eq:energy}
 \mathcal E(f,E,B)=\iint_{\mathbb R^6}\sqrt{1+|p|^2}f(x,p)\,dx\,dp
       +\frac1{8\pi}\int_{\mathbb R^3}(|E|^2+|B|^2)\,dx.
\end{equation}
Here $C_b^m$ denotes functions with bounded continuous derivatives
through order $m$; $H^m$ is the usual unweighted $L^2$ Sobolev space.
By a classical solution on a closed time interval we mean that $f,E,B$
are jointly $C^1$ up to its endpoints, that the integrals in
\eqref{eq:moments} are finite at every point, and that
\eqref{eq:vlasov}--\eqref{eq:constraints} hold pointwise.

\begin{theorem}\label{thm:main}
There exist nonnegative initial particle data
\[
 f_0\in C^\infty(\mathbb R^6)\cap C_b^7(\mathbb R^6)\cap H^5(\mathbb R^6),
\]
supported in a fixed compact spatial annulus, and initial fields
\[
 E_0\in C_b^\infty(\mathbb R^3)\cap\bigcap_{m\ge0}H^m(\mathbb R^3),
 \qquad B_0=0,
\]
with the following properties. The Gauss constraints hold and
$\mathcal E(f_0,E_0,B_0)<\infty$. For some $\tau>0$ there is a
finite-energy classical solution on $[0,\tau]$ with these data. There
is no classical solution with these data on $[0,1]$.
The initial data are invariant under simultaneous rotations of position
and momentum, but the last assertion places no symmetry assumption
on a putative continuation.
\end{theorem}

The local-existence input for finite truncations is the established
compact-data theory and bounded-momentum continuation of
Glassey--Strauss~\cite{GS}; we use the precise formulation recorded by
Luk--Strain~\cite[Theorem~1.1 and footnote~1]{LS}. Each truncation meets
its compact-support and $H^5$ hypotheses. We derive all uniform estimates
needed to pass to the noncompact datum. Both counterexample constructions
use only this local theory and its continuation criterion.

\section{High-momentum trajectories}

For fields $E,B$, characteristics satisfy
\[
 \dot X(s)=v(P(s)),\qquad
 \dot P(s)=E(s,X(s))+v(P(s))\times B(s,X(s)).
\]
The elementary inequality
\begin{equation}\label{eq:dv}
 \|Dv(q)\|\le (1+|q|^2)^{-1/2}
\end{equation}
controls their deviation from free streaming. All constants denoted by
$C$ below are independent of the shell index and the number of shells.

\begin{lemma}\label{lem:characteristic}
Suppose $C^1$ fields are bounded by $|E|+|B|\le K$ on
$[0,1]\times\overline{B(0,1)}$. For the backward characteristic through
$(1,0,p)$ with $|p|\ge2K+2$, let $(X_0,P_0)$ be its value at time zero.
Then
\begin{equation}\label{eq:focus-bound}
 |P_0-p|\le K,\qquad |X_0+v(P_0)|\le \frac{CK}{|p|}.
\end{equation}
More generally, if the fields are bounded by $M$ along all backward
trajectories from $(t,x,p)$, $0\le t\le1$, then for $|p|\ge2Mt+2$,
\begin{equation}\label{eq:local-bound}
 |P_0-p|\le Mt,\qquad
 |X_0+v(P_0)-[x+(1-t)v(p)]|\le \frac{CMt}{|p|}.
\end{equation}
\end{lemma}
\begin{proof}
The speed is less than one, so the first backward trajectory stays
in the closed unit ball. Its force has magnitude at most $K$;
hence $|P(s)-p|\le K$. The momenta and the line segments between
them lie in the ball $B(p,K)$, on which $|q|\ge|p|/2$.
Applying \eqref{eq:dv} gives
\[
 |X_0+v(P_0)|
 =\left|\int_0^1[v(P_0)-v(P(s))]\,ds\right|
 \le CK/|p|.
\]
For the second assertion $|P(s)-p|\le Mt$ and
\[
 X_0+v(P_0)-x-(1-t)v(p)
 =[v(P_0)-v(p)]-\int_0^t[v(P(s))-v(p)]\,ds.
\]
The same derivative bound proves \eqref{eq:local-bound}.
Bounded force also ensures existence of the backward trajectory
throughout the indicated interval.
\end{proof}

\section{Initial packets and smooth charge}\label{sec:packets}

Choose radial $C^\infty$ functions $0\le\phi,\psi\le1$ such that
$\phi=1$ on $|z|\le1$, $\phi=0$ on $|z|\ge2$,
$\operatorname{supp}\psi\subset\{1<|q|<2\}$, and
$\psi=1$ on $5/4\le|q|\le7/4$. For $k\ge1$ set
\begin{equation}\label{eq:scales}
 P_k=2^{10k},\qquad \delta_k=P_k^{-2/5}=2^{-4k},
 \qquad R_k=P_k^{7/10}=2^{7k}.
\end{equation}
The primary packets and their densities are
\begin{equation}\label{eq:packet}
 F_k(x,p)=P_k^{-3}\psi(p/P_k)
        \phi\bigl((x+v(p))/\delta_k\bigr),
 \qquad \rho_k(x)=\int F_k(x,p)\,dp.
\end{equation}

\begin{lemma}\label{lem:initial-density}
The functions $\rho_k$ are radial and supported in a fixed annulus
$3/4<|x|<5/4$, within a radial shell of thickness $C\delta_k$.
For every nonnegative integer $a$,
\begin{equation}\label{eq:density-bounds}
 \|D_x^a\rho_k\|_\infty\le C_a\delta_k^{2-a},\qquad
 \|D_x^a\rho_k\|_2^2\le C_a\delta_k^{5-2a}.
\end{equation}
The mass of $F_k$ is a fixed positive constant times $\delta_k^3$,
and its kinetic energy is at most $CP_k\delta_k^3$.
\end{lemma}
\begin{proof}
For $|p|\asymp P_k$, one has $|v(p)|=1+O(P_k^{-2})$.
The support condition $|x+v(p)|\le2\delta_k$ therefore confines
$|x|$ to the asserted shell. At fixed $x$ and $|p|$, the permitted
directions $p/|p|$ form a spherical cap of area at most $C\delta_k^2$:
the sphere of radius $|v(p)|$, bounded above and below by positive
constants, is intersected with a ball of radius $2\delta_k$.
An $x$ derivative costs $\delta_k^{-1}$ and does not enlarge this cap.
Integrating over the momentum shell of volume $O(P_k^3)$ proves
the first estimate. The spatial shell has volume $O(\delta_k)$,
giving the second. For the mass, integrate in $x$ first and translate
by $-v(p)$. The kinetic estimate follows from
$\sqrt{1+|p|^2}\le CP_k$ on the support.
\end{proof}

The sum of the primary densities need not have all bounded derivatives
at $|x|=1$. To make it smooth while retaining nonnegative particle data,
choose a radial $H\in C_c^\infty(\mathbb R^3)$, supported in
$1/2<|x|<2$, equal to one on the support of every $\rho_k$.
Take a fixed $C_0$ large enough that
\begin{equation}\label{eq:background-density}
 b_k(x):=C_0\delta_k^2H(x)-\rho_k(x)\ge0.
\end{equation}
Choose a nonnegative radial $\chi\in C_c^\infty(\mathbb R^3)$,
supported in $1<|q|<2$, with integral one. Define
\begin{equation}\label{eq:datum}
 G_k(x,p)=b_k(x)R_k^{-3}\chi(p/R_k),\qquad
 f_0(x,p)=\sum_{k=1}^\infty(F_k+G_k)(x,p).
\end{equation}
Each of the two families of momentum shells is disjoint, so their
combined overlap multiplicity is at most two. The sum is locally finite
in phase space and is therefore $C^\infty$. It is nonnegative and
invariant under $(x,p)\mapsto(Ox,Op)$ for $O\in SO(3)$.
Its spatial density is exactly
\begin{equation}\label{eq:smooth-density}
 \rho_0(x)=C_0 H(x)\sum_{k=1}^\infty\delta_k^2.
\end{equation}
Set $B_0=0$ and, for $r=|x|>0$, put
\begin{equation}\label{eq:initial-field}
 E_0(x)=\frac{m_0(r)}{r^3}x,
 \qquad m_0(r)=4\pi\int_0^r s^2\rho_0(s)\,ds,
 \qquad E_0(0)=0.
\end{equation}
The field vanishes near zero, is smooth, and decays as $r^{-2}$ at
infinity. All of its derivatives are bounded and square integrable.
The initial Gauss constraints follow directly.

\begin{proposition}\label{prop:regularity}
The datum in \eqref{eq:datum} has finite particle energy and belongs
to $C_b^7(\mathbb R^6)\cap H^5(\mathbb R^6)$. Its initial field
has finite energy and belongs to every $H^m$ and to $C_b^\infty$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:initial-density} bounds the primary particle energy by
\begin{equation}\label{eq:energy-sums}
 C\sum_kP_k\delta_k^3=C\sum_kP_k^{-1/5}<\infty.
\end{equation}
The background has mass at most $C\delta_k^2$ and momentum
comparable to $R_k$, so its particle energy is at most
\begin{equation}\label{eq:background-energy}
 C\sum_kR_k\delta_k^2=C\sum_kP_k^{-1/10}<\infty.
\end{equation}
These estimates include the entire positive correction. For example,
the first primary shell has $P_1=1024$, $\delta_1=1/16$ and energy
scale $1/4$, while its background has $R_1=128$ and energy scale $1/2$.

For total derivative order at most seven, pure $x$ derivatives give
the largest bounds. The primary bound is
$CP_k^{-3}\delta_k^{-7}=CP_k^{-1/5}$; for the background it is
$CR_k^{-3}\delta_k^{-5}=CP_k^{-1/10}$, by
\eqref{eq:density-bounds} and \eqref{eq:background-density}.
For each $r\ge1$, $D_p^r v=O(P_k^{-r})$ on the primary shell;
a momentum derivative can thus introduce $P_k^{-1}\delta_k^{-1}$
or a better factor. Derivatives of the momentum cutoffs cost
$P_k^{-1}$ or $R_k^{-1}$. The same bounds therefore dominate all
mixed derivatives of the indicated total orders. Bounded overlap
proves $f_0\in C_b^7$.

For the $H^5$ norm, the primary packet has spatial volume
$O(\delta_k^3)$ for each $p$, and momentum volume $O(P_k^3)$.
Each derivative of total order at most five consequently has squared
$L^2$ norm at most
\begin{equation}\label{eq:primary-h5}
 CP_k^{-3}\delta_k^{3-10}=CP_k^{-1/5}.
\end{equation}
For the background, integrating the rescaled $\chi$ and using
\eqref{eq:density-bounds} gives the corresponding bound
\begin{equation}\label{eq:background-h5}
 CR_k^{-3}(\delta_k^4+\delta_k^{-5})\le CP_k^{-1/10}.
\end{equation}
Both series converge; bounded overlap proves the Sobolev assertion.
The field assertions follow from \eqref{eq:initial-field}, including
its smoothness near zero and its differentiated Coulomb tail.
\end{proof}

\section{A common local classical lifespan}\label{sec:lifespan}

Let $f_0^N$ be \eqref{eq:datum} truncated at $k=N$ and let
$E_0^N$ be the field of $\rho_0^N=C_0H\sum_{k\le N}\delta_k^2$.
These are smooth compatible data with compact particle support.
Compact-data local theory supplies a classical solution; the usual
differentiated equations preserve smoothness for each fixed truncation.
Uniqueness and rotation covariance preserve simultaneous rotations.
A smooth radial divergence-free magnetic field is zero. The electric
field is radial, and Gauss' law gives
\begin{equation}\label{eq:radial-field}
 B^N=0,\qquad E^N(t,x)=\frac{m^N(t,r)}{r^3}x,
 \qquad m^N(t,r)=4\pi\int_0^r s^2\rho^N(t,s)\,ds.
\end{equation}

\begin{lemma}\label{lem:radial}
For a smooth radial density $\rho$ supported in $|x|\le3$, its field
in \eqref{eq:radial-field} satisfies
\begin{equation}\label{eq:radial-c1}
 \|E\|_\infty+\|D_xE\|_\infty\le C\|\rho\|_\infty,
 \qquad \|D_x^2E\|_\infty\le C\|D_x\rho\|_\infty.
\end{equation}
\end{lemma}
\begin{proof}
Write $E(x)=a(r)x$, where
$a(r)=4\pi r^{-3}\int_0^r s^2\rho(s)\,ds$.
Then $|a|\le(4\pi/3)\|\rho\|_\infty$ and
$ra'=4\pi\rho-3a$. This bounds $D_xE$; the support bound
controls $E$ itself inside and outside the ball of radius three.
Also
\[
 4\pi\rho(r)-3a(r)
 =\frac{12\pi}{r^3}\int_0^r s^2[\rho(r)-\rho(s)]\,ds,
\]
so $|a'|\le C\|D_x\rho\|_\infty$. Differentiating $ra'$ yields
$ra''=4\pi\rho'-4a'$. Cartesian second derivatives of $a(r)x$
are bounded by $C(|a'|+r|a''|)$. This proves the second estimate
away from zero, and smoothness extends it through zero.
\end{proof}

\begin{proposition}\label{prop:local}
There exists $\tau>0$, independent of $N$, such that the truncated
solutions exist on $[0,\tau]$. A subsequence converges locally in
$C^1$ to a finite-energy classical solution with initial data
$(f_0,E_0,0)$.
\end{proposition}
\begin{proof}
We first bound the density and force uniformly. Bootstrap
$\|E^N\|_\infty\le M$ on an interval of length
$\tau\le1/2$. Choose $\tau$ so that $M\tau$ is smaller than
fixed small multiples of $P_1\delta_1$ and $R_1$.
Let $F_k^N,G_k^N$ denote the initial packets transported by this
solution's characteristic flow; their sum is $f^N$.
The momentum change is at most $M\tau$. Thus a transported primary
packet has $|p|\asymp P_k$, and Lemma~\ref{lem:characteristic} gives
\begin{equation}\label{eq:transported-cap}
 F_k^N(t,x,p)\ne0\quad\Longrightarrow\quad
 |x+(1-t)v(p)|\le C\delta_k.
\end{equation}
Indeed the error is at most $CM\tau/P_k$, and
$P_k\delta_k$ increases with $k$. Because $1-t\ge1/2$, the same
spherical-cap argument as in Lemma~\ref{lem:initial-density} confines
the permitted momentum directions at fixed $x,|p|$ to area
$C\delta_k^2$. The amplitude is at most $P_k^{-3}$, giving
$\int F_k^N\,dp\le C\delta_k^2$.
For the background, $|p|\asymp R_k$ and
$0\le G_k^N\le C\delta_k^2R_k^{-3}$, so
$\int G_k^N\,dp\le C\delta_k^2$ without an angular estimate.
Consequently
\begin{equation}\label{eq:local-density}
 \sup_{N,t,x}\rho^N(t,x)\le C\sum_{k\ge1}\delta_k^2=:D<\infty
\end{equation}
throughout the bootstrap interval. Particle speeds are less than one,
so spatial support stays in $|x|\le3$. Lemma~\ref{lem:radial} bounds
the field by $CD$. Choose $M>2CD$, enlarging it if necessary to
dominate all initial fields, and then choose $\tau$ as above.
The bootstrap improves strictly. For each fixed $N$ its momentum
support remains bounded by its initial bound plus $M\tau$.
Compact-data continuation~\cite[Theorem~1.1]{LS} therefore extends
it to this common $\tau$.

To obtain a classical limit, \eqref{eq:radial-c1} first bounds
$D_xE^N$ uniformly. The variational equations and Gronwall's inequality
give uniform first derivatives of the characteristic flows and their
inverses. The initial first-derivative envelopes of $F_k,G_k$ are,
respectively,
\[
 CP_k^{-3}\delta_k^{-1},\qquad CR_k^{-3}\delta_k.
\]
Their momentum derivatives satisfy smaller bounds. The chain rule,
\eqref{eq:transported-cap}, and the background shell-volume estimate
give
\begin{equation}\label{eq:local-derivative}
 \sup_{N,t,x}\int|D_xf^N(t,x,p)|\,dp
 \le C\sum_{k\ge1}\delta_k<\infty.
\end{equation}
In particular $D_x\rho^N,D_xj^N$ are uniformly bounded, and
Lemma~\ref{lem:radial} bounds $D_x^2E^N$ uniformly using only one
derivative of $\rho^N$.

Since $B^N=0$, Maxwell's equation gives
$\partial_t E^N=-4\pi j^N$. It also bounds
$\partial_tD_x E^N$ using \eqref{eq:local-derivative}.
For the remaining second time derivative, integrate the Vlasov equation
against $v_i$ to obtain, with summation over $l$,
\begin{equation}\label{eq:current-time}
 \partial_t j_i^N
 =-\partial_{x_l}\int v_i v_l f^N\,dp
   +E_l^N\int(\partial_{p_l}v_i)f^N\,dp.
\end{equation}
Integration by parts is legitimate for each compact truncation.
Equations~\eqref{eq:local-density}--\eqref{eq:local-derivative}
and $|v|,\|Dv\|\le1$ bound this expression uniformly.
Thus the fields have uniformly bounded second spacetime derivatives.

On any compact momentum set, all backward initial momenta remain
in a fixed larger compact set. There $f_0^N=f_0$ for all sufficiently
large $N$. Uniform second spatial derivatives of $E^N$ give uniform
second phase-space derivatives of the characteristic flows.
The resulting local second derivatives of $f^N$, together with the
Vlasov equation and the field time-derivative bounds, bound all its
second spacetime and phase-space derivatives on compact sets.
Arzel\`a--Ascoli and a diagonal argument yield
\[
 f^N\longrightarrow f,\qquad E^N\longrightarrow E
 \quad\hbox{locally in }C^1([0,\tau]\times\mathbb R^6)
 \quad\hbox{and }C^1([0,\tau]\times\mathbb R^3),
\]
respectively, along a subsequence.

The charge and current integrals pass to the limit as well.
The contribution of omitted high primary and background shells is
bounded uniformly in $N,t,x$ by the corresponding tail of
$C\sum_k\delta_k^2$; for their first spatial derivatives the bound
is the tail of $C\sum_k\delta_k$. A bounded momentum displacement
enlarges any momentum cutoff by at most $M\tau$, so these shell bounds
give uniformly small momentum tails. Integrals over bounded momentum
sets converge locally uniformly by the $C^1$ convergence.
The limit therefore satisfies the Vlasov equation, both Maxwell
equations and both Gauss constraints. Nonnegativity and initial values
are preserved.

Finally, the compact truncations conserve the nonnegative energy
\eqref{eq:energy}, and their initial energies are uniformly bounded
by Proposition~\ref{prop:regularity}. Fatou's lemma gives finite
particle and field energy at each time of $[0,\tau]$.
This proves local finite-energy classical solvability.
\end{proof}

\section{Excluding classical continuation}\label{sec:focus}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The construction and Propositions~\ref{prop:regularity}
and~\ref{prop:local} establish all initial-data and local-existence
assertions. Suppose a classical solution with these data exists on
$[0,1]$. Its fields have a finite bound
\[
 K=\sup_{[0,1]\times\overline{B(0,1)}}(|E|+|B|).
\]
For each sufficiently large $k$, take any final momentum in the annulus
\begin{equation}\label{eq:final-annulus}
 \frac43P_k\le|p|\le\frac53P_k.
\end{equation}
Lemma~\ref{lem:characteristic} shows that $|P_0-p|\le K$.
For large $k$ this puts $P_0/P_k$ in the plateau
$5/4\le|q|\le7/4$ of $\psi$. Moreover,
\[
 |X_0+v(P_0)|\le CK/P_k<\delta_k,
\]
because $P_k\delta_k=P_k^{3/5}\to\infty$. Thus
$F_k(X_0,P_0)=P_k^{-3}$. Constancy along characteristics and
nonnegativity of all initial packets give
\[
 f(1,0,p)=f_0(X_0,P_0)\ge P_k^{-3}
 \quad\hbox{for all }p\hbox{ in \eqref{eq:final-annulus}}.
\]
The annuli are disjoint and each has volume $cP_k^3$ for a fixed
$c>0$. It follows that
\begin{equation}\label{eq:infinite-density}
 \rho(1,0)=\int_{\mathbb R^3}f(1,0,p)\,dp
 \ge\sum_{k\text{ sufficiently large}}c=+\infty.
\end{equation}
This contradicts the definition of a classical solution, and also
the Gauss constraint for a $C^1$ electric field. No symmetry of the
hypothetical continuation has been used.
\end{proof}

The contradiction uses bounded fields on a hypothetical classical
continuation. It establishes failure of classical existence through
time one. The argument leaves the first breakdown time undetermined.

\section{The momentum-envelope threshold}\label{sec:envelopes}

Let $a:[0,\infty)\to[0,\infty)$ be bounded and nonincreasing. We call
$a$ a momentum envelope on a spatial set $D$ if
$f_0(y,p)\le a(|p|)$ for every $y\in D$ and $p\in\mathbb R^3$.

\begin{theorem}\label{thm:envelope}
If $\int_1^\infty r^2a(r)\,dr=\infty$, the initial data in
Theorem~\ref{thm:main} can be chosen with $f_0(x,p)\le a(|p|)$
everywhere. If $\int_1^\infty r^2a(r)\,dr<\infty$ and $a$ is a momentum
envelope on the closed ball $\overline B_t(x)$, the density transported to
$(t,x)$ by classical characteristics satisfies
\begin{equation}\label{eq:impulse-envelope}
 \rho(t,x)\le 4\pi\left(\frac{a(0)J^3}{3}
             +\int_0^\infty (s+J)^2a(s)\,ds\right),\qquad
 J=\int_0^t\sup_{|y-x|\le t-s}|E(s,y)|\,ds .
\end{equation}
In particular, this density remains bounded as the tip varies over a
family of such cones with the same envelope and uniformly bounded $J$.
\end{theorem}

\begin{proof}
For the upper bound, follow a characteristic backwards from $(t,x,p)$.
Its initial position belongs to $\overline B_t(x)$.
The magnetic force is perpendicular to the momentum. Differentiating
$\sqrt{\varepsilon^2+|P(s)|^2}$ along the trajectory bounds the magnitude
of its derivative by $|E(s,X(s))|$. Letting $\varepsilon$ decrease to zero
gives $|P(0)|\ge (|p|-J)_+$, where $u_+=\max(u,0)$.
Thus $f(t,x,p)\le a((|p|-J)_+)$. Integration in spherical coordinates,
split at radius $J$, gives \eqref{eq:impulse-envelope}. Boundedness of
$a$ handles the origin and the assumed integral controls the tail.

Now suppose the integral diverges. Keep $P_k,\delta_k,F_k,b_k,H$ from
Section~\ref{sec:packets}, and change the background momentum scale to
$R_k=P_k^{3/4}$. With the same normalized bump $\chi$, set
\[
 G_k=b_k R_k^{-3}\chi(p/R_k),\qquad
 \lambda_k=\min\{1,P_k^3 a(2P_k)\},\qquad
 f_0=c\sum_{k\ge1}\lambda_k(F_k+G_k).
\]
The heights of $F_k$ and $G_k$ are at most $P_k^{-3}$ and
$C\delta_k^2 R_k^{-3}=CP_k^{-61/20}$, respectively.
Both have $|p|\le2P_k$. Since the combined overlap multiplicity is at
most two, a fixed sufficiently small $0<c\le1$ gives $f_0\le a(|p|)$.
Monotonicity and $P_{k+1}/P_k=2^{10}$ give
\[
 \int_{2P_k}^{2P_{k+1}}r^2a(r)\,dr\le C P_k^3a(2P_k).
\]
The series of the right-hand terms diverges. If infinitely many of the numbers $P_k^3a(2P_k)$ exceed one, their
capped sum diverges. Otherwise only finitely many terms are changed. Thus $\sum_k\lambda_k=\infty$.

The initial charge is $cC_0H\sum_k\lambda_k\delta_k^2$. Take its radial
electric field \eqref{eq:initial-field} and $B_0=0$. The weighted packets
are locally finite in phase space. The primary estimates of
Proposition~\ref{prop:regularity} still hold. For the backgrounds
the energy per shell is at most $CR_k\delta_k^2=CP_k^{-1/20}$.
Derivatives through order seven are bounded by
$CR_k^{-3}\delta_k^{-5}=CP_k^{-1/4}$. The squared $H^5$ bound per
shell is $CR_k^{-3}(\delta_k^4+\delta_k^{-5})$, which is summable.
This gives all initial regularity and energy assertions in
Theorem~\ref{thm:main}.

For local existence apply the truncation argument of
Proposition~\ref{prop:local}. Its primary cap estimate is unchanged.
On the same field bootstrap the transported background has height at
most $C\lambda_k\delta_k^2R_k^{-3}$ on a momentum annulus of volume
$O(R_k^3)$. The new $R_1$ is larger than the original one, so the
restriction on $M\tau$ there still suffices. The density and the first
spatial derivative integrated in momentum are bounded per shell by
$C\delta_k^2$ and $C\delta_k$, respectively. For the latter bound use
initial derivative heights $CP_k^{-3}\delta_k^{-1}$ and
$CR_k^{-3}\delta_k$ and the uniform first derivative of the flow.
Both series converge. The radial field bounds, common lifespan,
local $C^1$ compactness and passage of the charge and current to the
limit now follow by the proof of Proposition~\ref{prop:local}.

Finally, a classical continuation through time one would have bounded
fields on the closed backward cone from $(1,0)$. Lemma~\ref{lem:characteristic}
places the initial point of every terminal momentum in
\eqref{eq:final-annulus} on the $k$th primary plateau for all sufficiently
large $k$. Its height is $c\lambda_k P_k^{-3}$ and the annulus has
volume comparable to $P_k^3$. Summing over the disjoint annuli would
give $\rho(1,0)\ge c'\sum_{k\gg1}\lambda_k=\infty$.
\end{proof}

For example, consider $a_\alpha(r)=(1+r)^{-3}[\log(e+r)]^{-\alpha}$
with $\alpha\ge0$. At large radii its weighted integral has the same
convergence as $\int_2^\infty dr/[r(\log r)^\alpha]$.
The counterexample fits under $a_\alpha$ for $0\le\alpha\le1$,
including the inverse logarithm. For $\alpha>1$,
\eqref{eq:impulse-envelope} gives a density bound for finite $J$.
The latter estimate leaves open whether $J$ stays finite up to a
prospective singular time.

\section{Global evolution from locally bounded initial momenta}\label{sec:localization}

\begin{theorem}\label{thm:localization}
Suppose $f_0\ge0,E_0,B_0$ are smooth, satisfy \eqref{eq:constraints}
at time zero and have finite total energy. Suppose that for each
bounded spatial ball $D$ there is a finite $P_D$ with $f_0(x,p)=0$
whenever $x\in D$ and $|p|>P_D$. Then the data admit a unique global
classical solution. It is smooth, conserves total energy and has bounded
momentum support on every bounded spacetime cylinder. The conclusion
holds without a size or symmetry assumption.
\end{theorem}

\begin{proof}
We use the global compact-data theorem of OpenAI~\cite{OAI}. It applies
to smooth compactly supported phase-space particle data and smooth
finite-energy fields with bounded derivatives of every order satisfying
the constraints. The substitution $f_{\rm OAI}=4\pi f$ gives its
normalization.

Fix $R>0$. Choose a smooth cutoff $0\le\eta\le1$ supported in $B_{2R}$
and equal to one near $\overline B_R$, both balls centered at zero.
The localized particle datum $\eta f_0$ has compact phase support. For
each initial field $U=E_0,B_0$, set
\[
 g=-\nabla\eta\cdot U,\qquad Dg(x)=x\int_0^1 s^2g(sx)\,ds,\qquad
 U^R=\eta U+Dg .
\]
The divergence of $Dg$ is the integral of $\partial_s(s^3g(sx))$
and hence equals $g$. On $B_R$ the correction vanishes. At $x=r\omega$
with $r>2R$, it equals
$\omega r^{-2}\int_0^{2R}u^2g(u\omega)\,du$.
Its derivatives of order $m$ decay as $O_m(r^{-2-m})$. Consequently
$U^R$ is smooth, belongs to $L^2$ with bounded derivatives of all
orders, and has divergence $\eta\,\operatorname{div}U$.
Both constraints hold for the extended data, and the compact-data
theorem gives their global smooth solution.

To see that extensions agree, fix $0<t<R$ and consider two classical
solutions sharing the original data on $B_R$. On the closed cone
$0\le s\le t$, $|x|\le R-s$, their fields are bounded. A backward
particle path stays in this cone since $|v|\le1$, and its momentum
changes by at most $t\sup(|E|+|B|)$. The two particle distributions
therefore vanish outside a common finite momentum ball $B_Q$ on the cone.
Write $h,e,b$ for the differences of $f,E,B$. The transport equation
for $h$ with the first force has source
$-(e+v\times b)\cdot\nabla_p f_2$. Define
\[
 H(s)=\int_{B_{R-s}}\left(|e|^2+|b|^2+\int_{\mathbb R^3}h^2\,dp\right)dx .
\]
The phase-space transport field has zero divergence because $v$ is a
momentum gradient. The boundary fluxes in the transport and Maxwell
energy identities are dominated by the energy removed by the shrinking
boundary, using $|v|\le1$ and $2|(e\times b)\cdot n|\le |e|^2+|b|^2$.
The derivative $\nabla_p f_2$ is bounded on the compact region in use,
and $|\delta j|^2\le |B_Q|\int h^2\,dp$. Cauchy--Schwarz in the
source terms gives $H'(s)\le C H(s)$. Since $H(0)=0$, Gronwall's
inequality gives agreement throughout the cone.

The cones $s+|x|<R$ exhaust all forward spacetime. Their consistent
solutions give a global smooth solution, and the same comparison gives
uniqueness in the stated classical class. Any bounded spacetime cylinder
lies in a cone with a finite momentum bound there. For energy conservation
write $u$ for the energy density in \eqref{eq:energy}. Its flux is
$S=\int p f\,dp+(E\times B)/(4\pi)$. The equations give
$\partial_tu+\operatorname{div}S=0$ and $|S|\le u$. Integrating over
shrinking and expanding balls yields
\[
 \int_{B_r}u(t)\,dx\le\int_{B_{r+t}}u(0)\,dx,\qquad
 \int_{B_r}u(0)\,dx\le\int_{B_{r+t}}u(t)\,dx .
\]
Letting $r\to\infty$ gives conservation of finite total energy.
\end{proof}

For example, $f_0(x,p)=e^{-|x|^2}\phi(p)$ with a nonnegative smooth
unit-ball bump $\phi$, its Coulomb electric field and $B_0=0$ satisfy
the theorem. The cloud extends throughout space. Its evolution inside
$B_1$ up to time two is determined by an extension of the data on $B_4$.

\begin{corollary}\label{cor:uniform}
If the data in Theorem~\ref{thm:localization} have bounded derivatives
of all orders and $f_0$ vanishes for $|p|>P_0$ everywhere, then for
each finite $T$ there is a single momentum bound on
$[0,T]\times\mathbb R^3$.
\end{corollary}

\begin{proof}
Center the preceding cutoff at $y$ with $R=T+2$ fixed. On each fixed
ball, the translated fields $U(y+\cdot)$ tend to zero in $C^6$ as
$|y|\to\infty$. Indeed they are precompact there by the bounded
derivatives, and the $L^2$ tail forces every limit to vanish. The same
reasoning applies to $f_0(y+\cdot,\cdot)$ on a fixed phase-space
cylinder using its finite mass, nonnegativity and uniform momentum
support. After extension the initial $H^6$ norms tend to zero. Inside $B_{2R}(y)$ this follows from the integral formula for $Dg$,
and outside from its differentiated $r^{-2}$ formula with coefficients
tending to zero.

Put $Y=\|f\|_{H^6}+\|(E,B)\|_{H^6}$ for the extended solutions.
While the momentum radius stays below $P_0+1$, the differentiated
energy estimate in the local-theory section of~\cite{OAI} and Sobolev
embedding give
\[
 Y(t)\le Y(0)+C_{P_0}\int_0^t (1+Y(s))Y(s)\,ds .
\]
The momentum radius increases by at most $C\int_0^t Y(s)\,ds$.
As long as $Y\le1$, Gronwall gives $Y(t)\le Y(0)e^{2C_{P_0}T}$.
For sufficiently distant centers this is smaller than both $1/2$ and
$1/[2C(1+T)]$, closing both bounds through $T$ by continuity.
Cone agreement gives the resulting radius $P_0+1$ at all these
centers. A single bounded cylinder covers the remaining centers, where
Theorem~\ref{thm:localization} gives a finite bound.
\end{proof}

For Schwartz particle data, Theorem~\ref{thm:envelope} always gives the
finite-impulse density bound. Wang's cylindrical-symmetry theorem~\cite{Wang}
gives global solutions for arbitrarily large such data when the fields
also have the required symmetry, satisfy the constraints and belong to
$H^s$ for an integer $s\ge6$. For general large nonsymmetric Schwartz
particle data, controlling the field up to every finite time remains
a separate question. Luk and Strain~\cite{LSnoncompact} give a
continuation criterion under a uniform bound on the time integrals of
the field along characteristics, subject to their data hypotheses.
Obtaining such an impulse bound for this data class remains open in our argument.

Huang, Wu and Xiong~\cite[Remark~1.4]{HWX} announce global classical
evolution for the full three-dimensional relativistic Vlasov--Maxwell
system with compatible $C_b^2$ fields and nonnegative $C^1$ particle
data satisfying, for some $a>1$ and $b_1,b_2>3$,
\[
 f_0(x,p)\lesssim\langle x\rangle^{-a}\langle p\rangle^{-b_1},
 \qquad |\nabla_{x,p} f_0(x,p)|\lesssim\langle p\rangle^{-b_2},
 \qquad \langle z\rangle=(1+|z|^2)^{1/2}.
\]
These conditions include nonsymmetric Schwartz particle data. The cited
paper proves a Vlasov--Poisson theorem and attributes the Maxwell result
to separate work. The primary plateaus of Theorem~\ref{thm:envelope}
cannot satisfy a uniform power bound with $b_1>3$, since it would imply
$\lambda_k\lesssim P_k^{3-b_1}$, contradicting $\sum_k\lambda_k=\infty$.

\section*{AI Assistance Disclosure}

OpenAI's GPT-6.2 Astra was used in an autoresearch loop and reported this discovery to the author.

\end{document}